%% file: main.tex
\documentclass[runningheads,envcountsame,envcountsect]{llncs}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,mathtools,booktabs,tabularx}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}
\usepackage{orcidlink}
\renewcommand{\orcidID}[1]{\unskip\,\orcidlink{#1}}
\hypersetup{bookmarksdepth=2,bookmarksnumbered=true,pdftitle={Quantum Lifting for Long-Message Hash Functions},pdfauthor={Chongxu Ren}}
\numberwithin{equation}{section}

\let\lncsproof\proof
\renewcommand{\proof}[1][Proof]{\renewcommand{\proofname}{#1}\lncsproof}
\AddToHook{env/proof/end}{\qed}
\allowdisplaybreaks[1]
\newcommand{\F}{\mathbb F}
\newcommand{\negl}{\operatorname{negl}}

\newcommand{\cE}{\mathcal E}
\newcommand{\cH}{\mathcal H}
\newcommand{\cM}{\mathcal M}
\newcommand{\cO}{\mathcal O}

\newcommand{\cS}{\mathcal S}
\newcommand{\ket}[1]{\lvert #1\rangle}
\newcommand{\bra}[1]{\langle #1\rvert}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\ind}{\mathbf 1}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\CR}{\mathrm{cr}}
\newcommand{\bad}{\mathsf{Bad}}
\newcommand{\dec}{\mathsf{dec}}
\newcommand{\reach}{\mathsf{Reach}}

\newcommand{\term}{\mathsf{term}}
\newcommand{\lab}{\mathsf{lab}}

\begin{document}
\title{Quantum Lifting for Long-Message Hash Functions}
\titlerunning{Quantum Lifting for Long-Message Hash Functions}
\author{Chongxu Ren\orcidID{0009-0006-6230-3375}\thanks{Two coauthors remain anonymous in this version.}}
\authorrunning{C. Ren}
\institute{Department of Computer Science and Technology,\\
Tsinghua University, Beijing, China\\
\email{rcx23@mails.tsinghua.edu.cn}}
\maketitle

\begin{abstract}
A known collision lets a quantum algorithm detect whether a verifier measures a message after measuring its digest. Yet an algorithm that detects this extra measurement need never exhibit a collision. We give local conditions under which classical collision resistance of the complete hash, quantum collision resistance and undetectability of the extra measurement (collapsing) are equivalent.

We count queries to public random functions and to public random permutations and their inverses. Local computation is unrestricted. The hash may make polynomially many calls, even along a single chain. Each call's address is an affine function of earlier states. Our criterion measures how much information about a state survives when the message varies, comparing all call types that can use the same address on the same table.

For a digest read from one designated call, we require that a uniform answer at each fixed address yield a uniform digest. Under our conditions, collapsing is then equivalent to a negligible upper bound on the collision probability of every pair of distinct messages chosen before any queries. We prove this by recovering the message from the digest and a partial table of calls. Controlling the effect of one new record lets us postpone a private copy of the decoded message until the algorithm has finished. The argument covers Merkle--Damg{\aa}rd, Davies--Meyer, sponge absorption, the first capacity block of Sponge-F and ordered trees.
\end{abstract}

\input{sections/01-introduction}
\input{sections/02-preliminaries}
\input{sections/03-local}
\input{sections/04-decoding}
\input{sections/05-recording}
\input{sections/06-lifting}
\input{sections/07-applications}

\section*{AI Disclosure}
OpenAI Codex assisted with drafting, mathematical exposition, comparisons with published constructions, and source checks.

\bibliographystyle{splncs04}
\bibliography{references}
\end{document}

%% file: sections/01-introduction.tex
\section{Introduction}\label{sec:intro}

Suppose we know two distinct messages $m,m'$ with the same digest. We can prepare the superposition $(\ket m+\ket{m'})/\sqrt2$ and ask a verifier to compute and measure its digest. Since both messages give the same digest, the measurement leaves their superposition intact. If the verifier also measures the message, the superposition becomes a mixture. A projection onto the original state succeeds with probability one in the first case and one half in the second.

Unruh's \emph{collapsing} property~\cite{unruh} requires that a quantum player with a polynomial query budget have only negligible advantage in detecting this extra measurement. The example explains why collapsing implies quantum collision resistance. The reverse implication poses a different problem. A distinguisher need only output one bit. Its decision can depend on interference among many messages, and it need never identify a pair with equal digests.

We study long-message hashes built from public random functions and permutations. The player can query the same primitives as the hash and has access to both directions of every permutation. We count queries and allow arbitrary local computation. In this model, when does classical collision resistance of the complete hash already imply collapsing?

The length of the message matters even for the simpler task of reporting a collision. Yamakawa and Zhandry~\cite{yz-ro} compare classical and quantum success in search problems with a classical verifier. Cojocaru et al.~\cite{chlyy} extend this comparison to permutations and ideal ciphers under size restrictions. The verifier's query budget matters in these comparisons. In a hash that makes one call per block, an evaluation trace can contain $L$ records for an $L$-block message. The trace determines the digest, but it gives no constant bound on the number of records needed to check it. Verifying two messages can take $2L$ calls. When $L$ grows polynomially with the security parameter, a loss exponential in this cost can make the bound vacuous.

\subsection{Our Results}

We give a criterion that depends on the inputs to individual calls. The calls on a message may form any directed acyclic graph of polynomial size and depth. They may share intermediate values and reuse the same primitive throughout. Each record consists of the primitive input and its answer. It supplies a state to later calls and can also supply an $h$-bit label to the digest. At each fixed input, a uniform answer must induce a uniform state and a uniform label, which may be correlated. The next address is affine in the incoming states. Its constant part may encode message blocks, counters and padding.

\paragraph{Lifting for the complete hash.}
Suppose the digest is the label of one designated call and there are at least two legal messages for all sufficiently large security parameters. Under the local conditions below, Theorem~\ref{thm:main} gives
\begin{equation}\label{eq:intro}
 \text{classical CR}\ \Longleftrightarrow\
 \text{quantum CR}\ \Longleftrightarrow\ \text{collapsing},
\end{equation}
where CR denotes collision resistance. All three properties refer to the complete hash with the same public primitives. In particular, the classical player can query a permutation in either direction even when the hash evaluates it only in the forward direction.

In fact, we can dispense with the classical player's queries altogether. Consider the largest collision probability of a pair chosen \emph{before any queries},
\[
 \max_{\substack{m,m'\in\cM_n\\m\ne m'}}
 \Pr_{\cO}\bigl[H^\cO(m)=H^\cO(m')\bigr],
\]
where $\cM_n$ is the message space and $\cO$ denotes the random primitives. Under the same conditions, all three properties in~\eqref{eq:intro} hold exactly when this maximum is negligible (Corollary~\ref{cor:fixed-pair}). The pair may depend on the security parameter $n$. The bound must hold uniformly over all pairs.

An equivalent test uses only the description of the hash. Write out the address of the designated call recursively, giving identical subcomputations the same variable and collecting their coefficients. The resulting expression, together with the name of its table, is the \emph{root term} $\alpha(m)$. Security is equivalent to eventual injectivity of $m\mapsto\alpha(m)$ and $h=\omega(\log n)$. For a polynomial list of such long labels, the corresponding injectivity test applies to the ordered tuple of root terms. The tuple may identify the message even when no single entry does.

\paragraph{Dependence on the message length.}
For Merkle--Damg{\aa}rd, Davies--Meyer, sponge absorption and the first capacity block of Sponge-F, let $c$ be the chaining width or sponge capacity. Consider a player making $q$ queries and requesting up to $j\ge1$ measurement challenges on messages of at most $L$ blocks. Including evaluation and reversal, the experiment uses at most $S=q+2jL$ queries. For injective encodings into nonempty block sequences and the output rules of Corollary~\ref{cor:chain}, the distinguishing advantage is
\[
 O\bigl(j S^{3/2}(2^{-c/2}+2^{-h/2})\bigr)
 \qquad\text{when } S+1\le 2^c/16 .
\]
The entire dependence on $L$ is through the query count $S$. In particular, $c,h=\omega(\log n)$ suffice for every polynomial message length and every polynomial choice of $q$ and $j$.

\subsection{Information Preserved by a Call}

Consider one step of Merkle--Damg{\aa}rd iteration and one absorption step of a sponge,
\[
 s_i=F(s_{i-1},m_i),\qquad
 (t_i,w_i)=P(t_{i-1}+m_i,w_{i-1}).
\]
Here $+$ denotes XOR. In Merkle--Damg{\aa}rd, the input to $F$ gives the previous state $s_{i-1}$ and the block $m_i$ in separate fields. The sponge splits its state into an outer word $t_i$ and a capacity word $w_i$. Changing $m_i$ can offset any change in the outer word $t_{i-1}$. The capacity word $w_{i-1}$ survives unchanged.

To see why the capacity suffices, suppose we are given a partial table of permutation calls. A record with input $(u,w)$ can follow a record with output $(t,w)$. If the capacity word singles out this predecessor, we recover the block as $u+t$. Repeating the argument recovers a chain of blocks. Sponge-F~\cite{spongef} illustrates why we allow the state to depend on the input as well as the answer. At a row with input $(u,v)$ and answer $(t,d)$, its capacity is $d+v$. For each fixed input this is uniform, even when the hash releases the entire final capacity.

Two complications arise on a shared table. A field reserved for the state in one kind of call may carry arbitrary message bits in another. Also, the player can request a later row first, or fix a permutation output and request its input. A single new record can then connect several earlier queries into a valid computation.

The three conditions in Definition~\ref{def:local} address these issues. For the \emph{forward rank} test, compare two calls that can address the same row. A state may feed several ports of either call, including none on one side. Add its linear maps on each side and take their difference. If the difference is nonzero, it must retain enough rank after removing all changes that either message offset can absorb. For \emph{inverse queries}, fix the key and the incoming states. Only a small fraction of the possible data inputs may be attainable as the message varies. Finally, a \emph{counting condition} ensures that the total error remains negligible after summing over choices of call types and predecessors. With constant fan-in and polynomially many types, rank and fixed-key codimension $\omega(\log n)$ suffice. The count involves the ports of at most two calls, irrespective of the depth of the graph.

\subsection{Recovery and the Measurement Experiment}

A partial table contains primitive inputs and answers in no particular order. Starting from constant addresses, we mark every record whose address can be formed from records already marked. On a good table each marked record has a unique term, and different marked records have different labels. Given the digest and a table containing the evaluation trace, we can therefore identify the root term and, by injectivity, the message.

The crucial point is to check uniqueness also at addresses whose answers are still missing. If a new forward query reaches such an address, its term is already determined before we see the answer. Section~\ref{sec:decoding} uses the local conditions to bound the probability that the answer creates an ambiguity, makes an old record reachable or changes the decoded message for a fixed digest.

A quantum query can erase a record as well as create one. To handle erasure, we compare two ways to make a private copy at the instant the verifier holds the evaluation trace. One copies the submitted message, implementing the extra measurement. The other copies the message decoded from the partial table. The two copies agree up to a small error. The bound on a single insertion then lets us move the second copy past the reversal of the hash and every subsequent query. Once the player has made its decision, a private copy has no effect on its acceptance probability.

\subsection{Relation to Prior Work}

Unruh~\cite{unruh-md} and Fehr~\cite{fehr} give conditions under which iteration preserves collapsing. Gunsing and Mennink~\cite{trees} study composition in tree modes. Our criterion works directly with the shared primitive tables and requires no separate collapsing assumption on each compression step. Gunsing's block-cipher templates~\cite{gunsing} distinguish chaining, message and frame bits. The affine model permits linear combinations of these fields and repeated uses of a state.

Zhandry~\cite{zhandry} introduced compressed random oracles. Section~\ref{sec:representation} uses Carolan's partial matchings~\cite{carolan}, the degree decomposition of Carolan and Majenz~\cite{cm} and Kim's comparison at a fixed row~\cite{kim}. Bounds on the effect of changing a database entry appear in work on compressed oracles~\cite{cms,cfhl}, online extraction~\cite{online} and measurements of database partitions~\cite{cdhz}. Here we identify the value to copy, prove that it changes rarely for long computations on shared tables and use it to characterize collapsing.

Carolan~\cite{carolan}, Carolan and Majenz~\cite{cm} and Kim~\cite{kim} give quantum search bounds for several hash constructions. For the sponge, Alagic et al.~\cite{sponge} establish quantum indifferentiability in their model. Our direct argument for the measurement experiment also applies to the first capacity block of the feed-forward construction of Guo et al.~\cite{spongef}. The extension to further measured output blocks in Section~\ref{sec:applications} makes no claim of multi-block indifferentiability.

%% file: sections/02-preliminaries.tex
\section{Preliminaries}\label{sec:model}

Write $n$ for the security parameter and $\log$ for the logarithm to base two. All sets are finite at each $n$. Messages, table names, keys, addresses, answers and digests have polynomial bit length. A nonnegative function is negligible, denoted by $\negl(n)$, if it is eventually smaller than $n^{-d}$ for every positive integer $d$. We use $+$ for addition in binary vector spaces and $\ind[E]$ for the indicator of an event $E$.

\subsection{Shared Tables}

The verifier and the player access the same oracle $\cO$, sampled once at the start of the experiment. A table name $\beta$ identifies one primitive. Distinct tables are independent, and all calls to a given primitive use the same table. We allow two kinds of tables, both with a binary vector space $\mathcal X_\beta$ of forward addresses.
\begin{itemize}
 \item A function table is a uniform random map from $\mathcal X_\beta$ to an answer alphabet $\mathcal Y_\beta$.
 \item A permutation family consists of independent uniform permutations $P_{\beta,k}$ of $\F_2^{b_\beta}$, indexed by keys $k$ in a binary vector space. A forward address is a pair $(k,x)$ and the answer is $P_{\beta,k}(x)$. An inverse query at $(k,y)$ gives $P_{\beta,k}^{-1}(y)$. A singleton key space gives a single public permutation.
\end{itemize}
Write $\Omega$ for the set of complete oracles, with the uniform distribution. Let $N$ be the minimum of the function alphabet sizes $|\mathcal Y_\beta|$ and the permutation sizes $2^{b_\beta}$. Let $N_P$ be the minimum over permutations alone, with $N_P=\infty$ if there are none.

\paragraph{Rows, records and partial tables.}
A \emph{row} consists of a table name and a forward address. A \emph{record} adds the full answer at that row. For example, the single record $(\beta,k,x,y)$ specifies both $P_{\beta,k}(x)=y$ and $P_{\beta,k}^{-1}(y)=x$. A \emph{database} $D$ is a set of records consistent with at least one complete oracle. Its size $|D|$ counts each permutation edge once.

An \emph{endpoint} $e$ specifies the argument of a query, including the table name, the key if present and the direction. Thus a function has row endpoints, and a permutation has both row and column endpoints. A database covers $e$ if it already contains the record answering that query. For an uncovered endpoint, let $\mathcal Y(D,e)$ consist of all answers compatible with $D$. A uniform completion of $D$ gives a uniform answer in this set. For a function the whole alphabet is available. For a permutation one chooses among the unused columns in a forward query or the unused rows in an inverse query. Write $D+(e,y)$ for the database after recording answer $y$ at $e$, always storing the record in forward order.

\paragraph{Query access.}
A classical player submits an endpoint and receives its answer. A quantum player can query a superposition of endpoints, including keys and directions, by applying
\[
 U_\cO\ket{e,w}=\ket{e,w+\cO(e)}.
\]
We use fixed binary encodings and pad answers with zeros to a common width. For padding we allow a dummy query that acts as the identity. The dummy symbol is excluded from all endpoint quantifiers and produces no record. We count primitive queries. Local computation and space are unrestricted, and the player may use advice independent of $\cO$. We optimize separately at each $n$.

\subsection{Collision and Measurement Experiments}

Let $H^\cO$ be a hash on a public message domain $\cM_n$ independent of $\cO$. Each message has an unambiguous register encoding that includes its length. The submitted register is supported on the span of $\{\ket m:m\in\cM_n\}$ and may be entangled with the player's side information. A deterministic evaluation uses at most $L$ forward calls, where $L\ge1$ grows at most polynomially in $n$. In a reversible evaluation the verifier keeps a \emph{trace} of the addresses and answers. It pads shorter evaluations with dummy calls to handle superpositions of messages of different lengths. Traces and retained lists omit this padding.

\begin{definition}[Collision resistance]\label{def:cr}
The player makes at most $q$ primitive queries and outputs a classical pair $(m,m')$. It succeeds if $m,m'\in\cM_n$, $m\ne m'$ and $H^\cO(m)=H^\cO(m')$. Verification is outside the player's budget. Let $p_C^{\CR}(q)$ and $p_Q^{\CR}(q)$ denote the optimal success probabilities for classical and quantum players, respectively. The hash is classically or quantum collision resistant if the corresponding probability is negligible for every polynomial $q$.
\end{definition}

\begin{definition}[Collapsing]\label{def:collapse}
Fix a bit $b$ for the entire experiment. At each challenge the player submits a message register. The verifier computes the digest and measures it in the computational basis. If $b=1$, the verifier also measures the message in that basis and keeps the outcome private. In both cases the player receives the message register and the measured digest and may continue querying the oracle.

The player may interleave at most $j$ challenges with at most $q$ direct quantum queries. The decision to request a challenge is classical and may depend on the history. Both budgets hold on every branch. Write $\Delta_j(q)$ for the supremum over such players of the absolute difference between their acceptance probabilities for $b=0$ and $b=1$. The hash is \emph{collapsing} if $\Delta_j(q)$ is negligible for every polynomial choice of $j$ and $q$.
\end{definition}

For a fixed oracle, write $z_m=H^\cO(m)$. On the matrix unit $\ket m\bra{m'}$ the challenge acts as
\begin{equation}\label{eq:channel}
 \ket m\bra{m'}\longmapsto
 \ind[z_m=z_{m'}]\ind[b=0\text{ or }m=m']\,
 \ket{m,z_m}\bra{m',z_{m'}}.
\end{equation}
The first indicator removes coherence between different digests. The second removes the remaining coherence between distinct messages when $b=1$. The challenge acts as the identity on the player's side information.

We implement each measurement by copying the measured value into a fresh private register. The verifier copies the digest both to the player and to a permanent private register. It copies the message to a separate private register only if $b=1$. It then reverses the evaluation, erasing the trace. Tracing out the private registers gives exactly~\eqref{eq:channel}. Evaluation and reversal together cost at most $2L$ primitive queries per challenge. We likewise keep private copies of intermediate classical decisions when purifying the experiment.

\begin{lemma}[Two-message test]\label{lem:two}
For every $q$,
\[
 p_C^{\CR}(q)\le p_Q^{\CR}(q)\le 2\Delta_1(q).
\]
\end{lemma}
\begin{proof}
Quantum access includes classical access. To prove the second inequality, run a quantum collision finder and read its proposed pair. Reject if the messages are equal or invalid. Otherwise submit $(\ket m+\ket{m'})/\sqrt2$ to one challenge and project the message onto the same vector, ignoring the digest~\cite{unruh}. On a collision, the projection succeeds with probability $1$ for $b=0$ and $1/2$ for $b=1$. On unequal digests the first indicator in~\eqref{eq:channel} already removes the cross terms, so the two probabilities agree. Averaging gives an advantage of half the collision finder's success probability. The player spends no queries checking the pair.
\end{proof}

%% file: sections/03-local.tex
\section{A Local Criterion for Long Messages}\label{sec:local}

In a two-block Merkle--Damg{\aa}rd computation with initial value $\mathrm{IV}$, the last call is
\[
 F\bigl(F(\mathrm{IV},m_1),m_2\bigr).
\]
Its numerical address consists of one chaining value and the block $m_2$. Its \emph{formal} address also tells us how the chaining value was computed. In particular, it distinguishes two choices of $m_1$ even if the sampled function happens to give them the same chaining value. We first define this distinction for a graph of calls. The local conditions will let us recover the formal description from numerical records.

\subsection{Calls and Root Terms}

A primitive answer can serve two purposes. It supplies a \emph{state} to later calls, and it may supply a \emph{label} to the digest. Both values can depend on the address at which the answer was obtained.

\begin{definition}[States and labels]\label{def:state}
For each table $\beta$ fix a binary state space $\cS_\beta$. For each address $x$, including the key when present, fix public maps
\[
 S_{\beta,x}:\mathcal Y_\beta\to\cS_\beta,\qquad
 Z_{\beta,x}:\mathcal Y_\beta\to\F_2^h.
\]
Here $\mathcal Y_\beta=\F_2^{b_\beta}$ for a permutation family. For uniform $Y$ in the full answer alphabet, $S_{\beta,x}(Y)$ must be uniform on $\cS_\beta$ and $Z_{\beta,x}(Y)$ uniform on $\F_2^h$. For a record $R=(\beta,x,y)$ write
\[
 s(R)=S_{\beta,x}(y),\qquad \lab(R)=Z_{\beta,x}(y).
\]
Every use of the same row uses the same two maps.
\end{definition}

Uniformity is required separately for each map. The state and label may coincide. For example, both may be the answer XORed with a fixed function of the address.

\begin{definition}[Affine calls]\label{def:affine}
A call of type $v$ has a target table $\beta(v)$ and $a_v$ ordered input ports. Port $i$ takes a state $s_i$ from a specified source table $\gamma(v,i)$. The address is
\begin{equation}\label{eq:address}
 b_v+u+\sum_{i=1}^{a_v}B_{vi}s_i,\qquad u\in U_v.
\end{equation}
The type fixes the vector $b_v$, the subspace $U_v$ of the address space and the linear maps $B_{vi}:\cS_{\gamma(v,i)}\to\mathcal X_{\beta(v)}$.

Each message $m$ specifies an acyclic graph of at most $L$ calls. For each call it specifies the type, the offset $u$ and, at each port, either an earlier call of the prescribed source table or the constant zero. These choices are independent of the oracle. A call supplying a state to another call is its \emph{child}. Several ports may use the same child.
\end{definition}

A call with no ports is a leaf. In the two-block example the first call is a leaf with address $(\mathrm{IV},m_1)$. The second has one port carrying the previous answer and an offset $(0,m_2)$. In general the type and offset can encode message blocks, padding and position. The affine space $b_v+U_v$ may contain more offsets than the legal messages use.

The hash reads the label of a designated root. More generally it may read an ordered list of $d\ge1$ root labels, with repetitions allowed. The list length $d$ is fixed for each $n$ and grows at most polynomially. The budget $L$ includes all calls needed for the list. We take $d=1$ for a single root.

\begin{definition}[Canonical term]\label{def:term}
Process the graph in topological order. A leaf with address $b$ has term $(\beta,b)$. For each subsequent call, replace every child state by a variable $X_\alpha$ indexed by that child's term $\alpha$ and ranging over its state space. Collect all coefficients of the same variable and discard zero sums. The term of the call is
\begin{equation}\label{eq:term}
 \bigg(\beta,\ b+\sum_{\alpha}D_\alpha X_\alpha\bigg),
 \qquad b=b_v+u,\qquad D_\alpha\ne0.
\end{equation}
Two terms agree if they have the same target table and the same affine function on the union of their variables, with absent coefficients set to zero. Write $\alpha(m)$ for the root term or, for a list, the ordered tuple of root terms.
\end{definition}

For the two-block example the terms are
\[
 \alpha_1=\bigl(F,(\mathrm{IV},m_1)\bigr),\qquad
 \alpha_2=\bigl(F,(X_{\alpha_1},m_2)\bigr).
\]
The second term determines $m_2$ directly and $m_1$ through the index of its variable. In a graph, two uses of a child in the same XOR sum cancel if their maps coincide. Two uses in distinct coordinate slots survive as a single variable mapped into both slots. Type names play no role in equality once the table and affine expression are fixed.

\begin{lemma}[Evaluation of a term]\label{lem:eval}
Equal terms give the same row, state and label on every complete oracle. Evaluating each distinct subterm of the roots once uses at most $L$ calls and yields the prescribed digest.
\end{lemma}
\begin{proof}
A constant term selects a fixed row. Inductively, children with the same term supply equal states. Collecting their coefficients therefore preserves the numerical address, including when the sum vanishes. Definition~\ref{def:state} fixes the state and label at this row. This proves the first assertion. Each surviving subterm comes from a node of the graph, so evaluating the subterms in order gives the same digest in at most $L$ calls.
\end{proof}

\subsection{Rank and Counting Conditions}

Two distinct address expressions can coincide numerically if the offsets compensate for a difference in their state contributions. For types $v,w$ with the same target, changes in the two offsets span $U_v+U_w$. Write $\pi_U$ for the quotient map $x\mapsto x+U$. Applying $\pi_{U_v+U_w}$ to an address difference removes exactly the changes that these offsets can absorb.

Fix a source table $\gamma$. Suppose one state from $\gamma$ fills a set $I$ of ports of $v$ and a set $I'$ of ports of $w$. Each selected port must accept a state from $\gamma$. Either set may be empty. The coefficient of this state in the difference of the two addresses is
\[
 D_{v,w,I,I'}=\sum_{i\in I}B_{vi}-\sum_{i\in I'}B_{wi}.
\]
Two types are \emph{disjoint} if they cannot produce the same address even when all port values and offsets vary independently over their allowed spaces. A separate coordinate carrying distinct fixed role bits, for example, makes two types disjoint.

\begin{definition}[Local conditions]\label{def:local}
Let $\tau$ be the number of types, $a\ge1$ an upper bound on their arities and $\rho=\rho(n)$ a positive integer. We impose three conditions.
\begin{enumerate}
\item \emph{Forward rank.} For every pair of types $v,w$ with the same target and intersecting address sets, including $v=w$, require for every choice of $\gamma,I,I'$ above that
\begin{equation}\label{eq:forward}
 D_{v,w,I,I'}\ne0\quad\Longrightarrow\quad
 \rank\bigl(\pi_{U_v+U_w}D_{v,w,I,I'}\bigr)\ge\rho.
\end{equation}
\item \emph{Inverse codimension.} For each type $v$ targeting a permutation family $\beta$, write addresses in key-first order and require
\begin{equation}\label{eq:inverse}
 b_\beta-\dim\{x:(0,x)\in U_v\}\ge\rho.
\end{equation}
\item \emph{Sparsity.} For every polynomially bounded integer $s=s(n)\ge0$, require
\begin{equation}\label{eq:sparsity}
 \left(\tau^2(s+2)^{2a}+(s+1)\tau(s+2)^a\right)2^{-\rho}
   =\negl(n).
\end{equation}
\end{enumerate}
\end{definition}

The forward test checks whether the coefficient is nonzero \emph{before} projection. Cancellation before projection means that the state already plays no role in the address difference. Cancellation only after projection means that the offsets can mask its entire contribution.

The inverse test fixes the key because the player may specify both the key and the output of a permutation. For fixed port values, two offsets that yield this key differ by $(0,x)\in U_v$. Thus the possible data inputs at this key form an empty set or an affine space of codimension at least $\rho$. In particular, $N_P\ge 2^\rho$ for the permutation families in use. We omit unused tables throughout, since their independent randomness can be simulated locally.

\begin{example}[Two calls to the same permutation]\label{ex:blocks}
A sponge absorbs a block $m\in\F_2^r$ at address $(t+m,w)$, with $w\in\F_2^c$. Its free subspace is $U=\F_2^r\times\{0\}$. Projecting away $U$ leaves the capacity word $w$. Both the forward rank and the inverse codimension are $c$.

Suppose another type feeds a child into the first $r$ bits alone. If its addresses can overlap the sponge addresses, select that port and no port on the sponge side. The coefficient is nonzero but its entire image lies in $U$, so the projected rank is zero. Testing each type only against itself would miss this comparison.
\end{example}

\begin{lemma}[Dependence on fan-in]\label{lem:fan}
For polynomially many types with $\tau\ge1$, condition~\eqref{eq:sparsity} is equivalent to $\rho=\omega(a\log n)$.
\end{lemma}
\begin{proof}
For each polynomial bound on $s$, the logarithm of the factor multiplying $2^{-\rho}$ is $O(a\log n)$. Thus $\rho=\omega(a\log n)$ suffices. Conversely, if $\rho\le Ca\log n$ infinitely often, choose $s=n^k$ with $2k>C$. The first summand in~\eqref{eq:sparsity}, including its factor $2^{-\rho}$, then exceeds one on that subsequence.
\end{proof}

\subsection{Lifting for Polynomial-Length Messages}

\begin{theorem}[Long-message lifting]\label{thm:main}
Let $H^\cO$ be a hash given by the graph model of Definitions~\ref{def:state} and~\ref{def:affine}. Assume the three conditions of Definition~\ref{def:local} and $|\cM_n|\ge2$ for all sufficiently large $n$. For a single root, the following statements are equivalent.
\begin{enumerate}
 \item $H^\cO$ is classically collision resistant.
 \item $H^\cO$ is quantum collision resistant.
 \item $H^\cO$ is collapsing.
 \item The root term map $m\mapsto\alpha(m)$ is injective for all sufficiently large $n$, and $h=\omega(\log n)$.
\end{enumerate}
For an ordered list of $d$ roots, assume in addition that $h=\omega(\log n)$. Then the first three statements are equivalent to eventual injectivity of the ordered tuple of root terms.
\end{theorem}

For a single root the output length matters only at parameters admitting at least two messages. For several roots, short labels may jointly carry substantial information. The list assertion uses a sufficient length assumption on each label and makes no claim that this assumption is necessary.

\subsection{Quantitative Bounds}

The cost of a long evaluation enters through the total number of queries. The loss at \emph{one} query depends on how many assignments of states to ports must be compared. With $s$ old records and one new record, each port has at most $s+2$ choices, including zero. Let $K(s)$ bound the number of choices of a type and an assignment to all its ports. To count only assignments that use the new record, distinguish one port carrying it and assign the others freely. The resulting bounds are
\[
 K(s)=\tau(s+2)^a,\qquad J(s)=\tau a(s+2)^{a-1}.
\]
Put
\begin{equation}\label{eq:eta}
\begin{aligned}
 A(s)&=2K(s)J(s)+sJ(s)+K(s),\\
 \eta_d(s)&=2\left(A(s)2^{-\rho}+(s+d)2^{-h}\right).
\end{aligned}
\end{equation}
The three terms of $A(s)$ count, respectively, comparisons of two address expressions, possible new ways of reaching an old record and ways of reaching the input of an inverse query. The label of a new record may also match one of $s$ old labels or $d$ prescribed digest coordinates. The factor two accounts for the permutation entries already used. In a chain with a constant number of types, $J(s)=O(1)$, so $A(s)=O(s+1)$.

\begin{theorem}[Quantitative lifting]\label{thm:quant}
In the same graph model, fix a parameter at which $m\mapsto\alpha(m)$ is injective. Assume the forward and inverse conditions~\eqref{eq:forward} and~\eqref{eq:inverse}. Let $q$ be the player's query budget and $j\ge1$ the challenge budget. Set $Q=q+2L$ and $S=q+2jL$. For $S+1\le N/16$,
\begin{align}
 p_Q^{\CR}(q)&=O\left(Q^2\bigl(\eta_d(Q)+(Q+1)/N\bigr)\right),\label{eq:collbound}\\
 \Delta_j(q)&=O\left(j S\left(\sqrt{\eta_d(S)}+\sqrt{(S+1)/N}\right)\right).\label{eq:measbound}
\end{align}
The constants are absolute. For~\eqref{eq:collbound} alone, $Q+1\le N/16$ suffices.
\end{theorem}

Section~\ref{sec:decoding} shows that adding one record changes the decoded message for a fixed digest with probability at most $\eta_d(s)$. It also proves the necessity of the single-root conditions. Section~\ref{sec:representation} relates the partial table to quantum queries. Section~\ref{sec:proof} proves Theorems~\ref{thm:quant} and~\ref{thm:main}.

%% file: sections/04-decoding.tex
\section{Decoding from a Partial Table}\label{sec:decoding}

A primitive record specifies an address and an answer. It gives no indication of which message, if any, led to the call. In the two-block example, the record at $(s,m_2)$ reveals $m_2$. To recover $m_1$ we would need to identify the call that supplied $s$. For a general graph we face the same problem at each input port, and the records may have been collected in any order.

\subsection{Reachability and Uniqueness}

We first determine which records could occur in an evaluation. We allow all connections and offsets permitted by the types, including combinations used by no legal message. The message domain will enter only in the last step of decoding.

\begin{definition}[Reachability]\label{def:reach}
Start with no marked records in a database $D$. In each round mark every record of $D$ whose row can be formed by a type and an allowed offset, filling each port with zero or with the state of an already marked record of the prescribed source table. The set of marked records when this process stops is $\reach(D)$.
\end{definition}

To distinguish two ways of forming a row, associate a variable $X_R$ with each reachable record $R$. Form an \emph{expression over records} by filling the ports of a type with these variables or zero, choosing an offset and collecting coefficients as in Definition~\ref{def:term}. Its \emph{numerical row} is the target table together with the address obtained by substituting $s(R)$ for every $X_R$. At this stage the variables name records. We have yet to recover the terms that produced them.

\begin{definition}[Unambiguous and good databases]\label{def:good}
A database $D$ is \emph{unambiguous} if any two expressions over $\reach(D)$ with the same numerical row are equal as formal expressions. It is \emph{good} if, in addition, distinct reachable records have distinct labels. Write $\bad$ for the event that the database is not good.
\end{definition}

Unambiguity tests even rows absent from $D$. Thus if the next query asks for a row that can already be formed, its expression is unique \emph{before} the answer is known. The empty database is good. In a compatible extension every old marking remains valid. Witnesses to ambiguity keep their formal difference and their numerical equality, and repeated labels remain repeated. Hence ambiguity and $\bad$ both persist under insertion.

\begin{lemma}[Stable terms]\label{lem:stable}
In an unambiguous database $D$ each reachable record $R$ has a unique term $\term_D(R)$ given by its marking derivation. Distinct reachable records have distinct terms. These terms persist under unambiguous extensions. If $D$ contains a complete evaluation trace, each record in that trace is reachable and its term agrees with that of the corresponding node.
\end{lemma}
\begin{proof}
When $R$ is first marked, choose an expression witnessing its row. Every other witness over the final reachable set gives the same formal expression by unambiguity. In particular, every variable with a nonzero coefficient names a record marked in an earlier round. Substituting $X_{\term_D(R')}$ for each such $X_{R'}$ therefore defines $\term_D(R)$ recursively.

On any complete oracle extending $D$, this term evaluates to the row of $R$. Indeed, by induction on the marking round, each child term reads its specified record, so the witness gives the prescribed address. If two terms agree, Lemma~\ref{lem:eval} now forces the corresponding rows to agree on any common completion. A consistent database contains only one record at a given row. This proves injectivity.

In an unambiguous extension the original witnesses still apply, even if some records can now be marked earlier. Uniqueness of the expressions and induction on the original rounds preserve all old terms.

Finally, proceed through an evaluation trace in graph order. Each node's children are already reachable, so its actual ports and offset witness reachability of its record. By induction, two uses of the same record have equal child terms. Conversely, equal child terms refer to the same record by injectivity. Combining coefficients over records thus gives exactly the canonical term of the node.
\end{proof}

\paragraph{The decoder.}
Fix an injective map $m\mapsto\alpha(m)$ and a digest $z=(z_1,\ldots,z_d)$. On a good database, find the unique reachable record $R_i$ carrying each label $z_i$. Repeated coordinates can use the same record. If all these records exist, solve
\[
 \alpha(m)=\bigl(\term_D(R_1),\ldots,\term_D(R_d)\bigr).
\]
Define $\dec_z(D)$ to be the unique solution $m\in\cM_n$ if it exists. Set $\dec_z(D)=\bot$ if there is no solution, if any record is missing or if $D$ is bad. This lookup uses only the database and the public description of the hash. The query model allows exhaustive enumeration of the message domain.

\begin{corollary}[Recovery on a trace]\label{cor:trace}
Assume that $m\mapsto\alpha(m)$ is injective. If a good database contains a trace with input $m$ and digest $z$, then $\dec_z(D)=m$. Any database containing traces of two distinct messages with the same digest is bad.
\end{corollary}
\begin{proof}
The trace supplies all the required reachable records. Lemma~\ref{lem:stable} identifies their terms, so $m$ solves the decoder's equation. Injectivity gives uniqueness. Applying this conclusion to both traces proves the second assertion.
\end{proof}

\subsection{The Effect of One Insertion}

Fix the database and an uncovered endpoint. The only randomness in this subsection is the answer drawn uniformly from the available partners. We need estimates uniform in the database, since the player may query a later call in the graph before any of its children.

For a uniform vector $Z$ in a binary vector space, a linear map $D_0$ and an affine subspace $b+U$ of its codomain,
\begin{equation}\label{eq:coset}
 \Pr[D_0 Z\in b+U]\le 2^{-\rank(\pi_U D_0)}.
\end{equation}
Indeed the event is $\pi_U D_0Z=\pi_U b$. The random variable on the left of this equality is uniform on its image because all nonempty fibres are translates of the kernel. One application of~\eqref{eq:coset} accounts for every offset in $b+U$.

For a permutation of size $R$ with at most $s$ recorded edges, at least $R-s$ partners remain. An event of probability $p$ for a uniform partner in the full set has probability at most $pR/(R-s)$ after those edges are excluded. This is at most $2p$ when $s\le N_P/2$. The same argument applies to rows and columns. Function answers need no correction.

\begin{lemma}[Reachability after one insertion]\label{lem:insert}
Assume~\eqref{eq:forward} and~\eqref{eq:inverse}. Let $D$ be unambiguous, with $|D|\le s\le N_P/2$. At a fixed uncovered endpoint insert a uniformly chosen available partner, forming a record $R_*$ and database $D'$. Except with probability at most $2A(s)2^{-\rho}$, $D'$ is unambiguous and
\[
 \begin{cases}
 \reach(D)\subseteq\reach(D')\subseteq\reach(D)\cup\{R_*\}
     &\text{for a forward query},\\
 \reach(D')=\reach(D)&\text{for an inverse query}.
 \end{cases}
\]
\end{lemma}
\begin{proof}
Put $W=\reach(D)$. Resume marking from $W$. The first additional mark, if any, must be $R_*$, since $W$ was already closed under marking old records. For a forward query the row of $R_*$ is fixed. If it cannot be formed from $W$, the reachable set and all expressions are unchanged. Otherwise unambiguity already determines the expression for this row. We bound two ways in which its random answer can matter.

\paragraph{An old record becomes reachable.}
Consider the first old record outside $W$ to be marked. Its witness uses only $W$ and $R_*$. The coefficient $D_0$ of $X_{R_*}$ must be nonzero. If it vanished, replacing all ports carrying $R_*$ by zero would give a witness over $W$ alone.

Fix the old target row, the type $v$ and the assignment of its ports. For some offset to yield this row we need
\[
 D_0s(R_*)\in b+U_v
\]
for a fixed $b$. Apply~\eqref{eq:forward} with $w=v$, taking $I$ to be the ports carrying $R_*$ and $I'$ empty. For a uniform full answer, Definition~\ref{def:state} and~\eqref{eq:coset} bound this probability by $2^{-\rho}$. There are at most $s$ old target rows and $J(s)$ assignments using $R_*$. This accounts for $sJ(s)$ in~\eqref{eq:eta}.

\paragraph{Two different expressions give the same row.}
If no old record becomes reachable, any new ambiguity has two witnesses over $W\cup\{R_*\}$. At least one uses $R_*$. If the coefficients of $X_{R_*}$ were equal, setting all its occurrences to zero would preserve both the formal difference and the numerical equality. This would contradict unambiguity of $D$.

Thus the difference $D_0$ of the two coefficients is nonzero. For fixed types $v,w$ and port assignments, equality for some choice of offsets requires
\[
 D_0s(R_*)\in b+U_v+U_w .
\]
The types have intersecting address sets. Equations~\eqref{eq:forward} and~\eqref{eq:coset} give the same probability bound $2^{-\rho}$ for a full answer. Choose a side that uses $R_*$, one of its $J(s)$ possible assignments and one of at most $K(s)$ assignments on the other side. This accounts for $2J(s)K(s)$. Both estimates concern the original draw of the answer. The assumption that no old record becomes reachable restricts the witnesses we need to count. We never condition the answer on this event.

\paragraph{An inverse query reaches a new row.}
The key and output are now prescribed. The input is random. If $R_*$ is marked, its first witness must use only $W$. For fixed ports the possible data inputs at the prescribed key form an empty set or a translate of $\{x:(0,x)\in U_v\}$. By~\eqref{eq:inverse} these inputs occupy at most a $2^{-\rho}$ fraction of the full data space. There are at most $K(s)$ assignments. If $R_*$ is never marked, the expressions being compared remain unchanged.

Summing the three counts gives $sJ(s)+2J(s)K(s)+K(s)=A(s)$. Allowing a factor of two for the exclusion of used partners proves the lemma.
\end{proof}

\begin{definition}[Change probability]\label{def:change}
For a function $\lambda$ of the database let
\[
 \chi_s(\lambda)=
 \max_{\substack{|D|\le s\\ e\ \mathrm{uncovered}}}
 \Pr_{y\in\mathcal Y(D,e)}[\lambda(D+(e,y))\ne\lambda(D)] ,
\]
where $y$ is uniform and the maximum over no choices is zero.
\end{definition}

\begin{lemma}[Stability of the decoder]\label{lem:change}
Assume~\eqref{eq:forward} and~\eqref{eq:inverse}. If $m\mapsto\alpha(m)$ is injective and $s\le N_P/2$, then
\[
 \chi_s(\ind_{\bad})\le\eta_d(s),
 \qquad \max_z\chi_s(\dec_z)\le\eta_d(s).
\]
\end{lemma}
\begin{proof}
A bad database stays bad and every decoder on it stays at $\bot$. Start from a good database and fix $z$. Outside the exceptions of Lemma~\ref{lem:insert}, only a new reachable forward record can change either function. Its label might equal an old reachable label or a coordinate of $z$. By Definition~\ref{def:state}, the probability of any of these equalities for a full answer is at most $(s+d)2^{-h}$. This estimate uses only the marginal law of the label. We add it to the earlier error without conditioning on the state.

After allowing for used partners, the total probability is at most $2A(s)2^{-\rho}+2(s+d)2^{-h}=\eta_d(s)$. Otherwise the database stays good, the old terms persist by Lemma~\ref{lem:stable} and the records matching $z$ are unchanged. This also preserves a previous decoder value of $\bot$.
\end{proof}

\subsection{Necessity of Injective Terms and Long Labels}

The converse in Theorem~\ref{thm:main} uses a classical player that chooses its pair without querying the oracle. Equal terms give such a pair immediately. For distinct terms the key fact is that, with high probability, one can expose the first root's label while leaving the second root's answer undetermined.

\begin{lemma}[Collision probability of a fixed pair]\label{lem:necessity}
If two distinct messages have the same tuple of root terms, a zero-query classical player can report a collision with certainty. For a single root under the three local conditions, any two fixed messages with distinct terms satisfy
\[
 \Pr_{\cO}[H^\cO(m)=H^\cO(m')]\ge 2^{-h}-\negl(n)
\]
uniformly over the choice of the pair.
\end{lemma}
\begin{proof}
In the first case the player can enumerate the public term map and select a repeated value. Lemma~\ref{lem:eval} guarantees equality of the digests on every oracle.

For the second case, order all distinct subterms of the two roots topologically. Evaluate each once by forward queries, starting from the empty database. Replace ports whose common child has cancelled by zero. Stop just before evaluating the later of the two roots.

As long as the database is unambiguous, the next term must address a fresh row. Otherwise its expression and an earlier witness would give the same numerical row over reachable records. Unambiguity would force the expressions to agree. Substituting the stable terms of the children would then identify two distinct subterms, a contradiction.

There are at most $2L$ insertions. By Lemma~\ref{lem:insert}, the probability of losing unambiguity before the last query is at most $4LA(2L)2^{-\rho}$ for all sufficiently large $n$. On every remaining prefix the first label is fixed and the later root addresses a fresh row. A uniform answer matches the first label with probability $2^{-h}$. For a permutation, removing at most $2L$ used partners changes the answer distribution by at most $2L/N_P$ in total variation. Hence
\[
 \Pr_{\cO}[H^\cO(m)=H^\cO(m')]
 \ge 2^{-h}-4LA(2L)2^{-\rho}-2L/N_P.
\]
The first loss is negligible by~\eqref{eq:sparsity}, using $J(s)\le K(2s+2)$ since $a\le2^a$. The second is negligible since $N_P\ge2^\rho$. Neither loss depends on the chosen pair.
\end{proof}

%% file: sections/05-recording.tex
\section{Recording Quantum Queries}\label{sec:representation}

The decoder in Section~\ref{sec:decoding} acts on a partial table. A quantum player, however, may query a superposition of addresses and later undo the query. Recording the addresses by measurement would change the experiment. We therefore represent the oracle register coherently as a superposition of databases.

The representation must satisfy two requirements. At the moment the verifier holds a trace, the database must contain its records up to a small error in norm. The same representation must simulate queries both before and after that moment, including the queries that erase the trace. Lemma~\ref{lem:representation} gives both estimates.

\subsection{Complete Tables and Partial Databases}

\paragraph{The complete oracle.}
Give a private register the Hilbert space $\cH=\mathbb C^\Omega$ with basis $(\ket{\cO})_{\cO\in\Omega}$. Initialize it in the uniform superposition $\ket{\omega}$ and use the controlled query $P$,
\[
 \ket{\omega}=\frac{1}{\sqrt{|\Omega|}}\sum_{\cO\in\Omega}\ket{\cO},
 \qquad
 P=\sum_{\cO\in\Omega}\ket{\cO}\bra{\cO}\otimes U_\cO,
\]
where $U_\cO$ is the query from Section~\ref{sec:model}. Each query leaves the basis value $\cO$ unchanged. Tracing out this register therefore gives the same experiment as sampling $\cO$ once at the outset.

For a set of records $A$, let $I_A$ project onto the complete oracles in $\Omega(A)=\{\cO\in\Omega:A\subseteq\cO\}$. An inconsistent $A$ gives the zero projection. After $s$ queries, each amplitude of the external registers, viewed as a function of $\cO$, is a linear combination of indicators of at most $s$ records. This motivates the degree spaces of Carolan and Majenz~\cite{cm}. Put $\cH_{\le-1}=\{0\}$ and, for $s\ge0$, let
\begin{equation}\label{eq:degree}
 \cH_{\le s}=\operatorname{span}\{I_A\ket{\omega}:|A|\le s\},
 \qquad \cH_s=\cH_{\le s}\ominus\cH_{\le s-1}.
\end{equation}
The space $\cH_s$ consists of the vectors in $\cH_{\le s}$ orthogonal to $\cH_{\le s-1}$. We say a vector has degree at most $s$ if its oracle register lies in $\cH_{\le s}$, allowing arbitrary external registers.

To verify the degree bound, observe that the matrix element of a query from $\ket{e,w}$ to $\ket{e,w'}$ tests the single equality $\cO(e)=w+w'$. Even for an inverse query this tests just one record. Multiplying an indicator by the test either gives zero or adds at most one record to its defining set. Thus $P$ raises degree by at most one. External operations preserve the degree bound, and the initial degree is zero. We write $\norm{A}_{\le s}$ for the operator norm restricted to inputs of degree at most $s$.

\paragraph{The database query.}
Use an orthonormal basis $\ket D$ indexed by consistent databases. Let $Q_A$ project onto databases containing $A$. The distinction between $I_A$ and $Q_A$ is essential. A record may be true of the sampled oracle without having been recorded in the database.

Fix an endpoint $e$. For every database $D$ missing $e$, group $D$ and its possible extensions into the block
\begin{equation}\label{eq:query-block}
 \operatorname{span}\big(\{\ket D\}\cup
      \{\ket{D+(e,y)}:y\in\mathcal Y(D,e)\}\big).
\end{equation}
These blocks partition the database basis. If a database covers $e$, deleting its unique record at $e$ recovers its base $D$. With $r=|\mathcal Y(D,e)|$ define
\begin{equation}\label{eq:swap}
 w_D=\frac1{\sqrt r}\sum_{y\in\mathcal Y(D,e)}\ket{D+(e,y)},\quad
 v=\ket D-w_D,\quad C=I-\ket v\bra v.
\end{equation}
Since $\norm v^2=2$, $C$ is a reflection. It exchanges $\ket D$ and the uniform extension $w_D$ and fixes their common orthogonal complement. On an extension $D+(e,y)$, let $T$ XOR $y$ into the query target. Thus an inverse query reads the row paired with the selected column. On the base $D$, let $T$ act as the identity.

The database query is $CTC$. The first exchange makes the answer available to $T$, and the second restores the representation. We control the operation by $e$ and use the identity on dummy queries. The query changes the number of records by at most one and is unitary on the entire database space. This last fact will matter when a private copy takes the state outside the space representing complete oracles.

\subsection{Query Simulation and Retained Records}

For a function cell the exchange $C$ stores the uniform answer vector in the empty slot, as in Zhandry's compressed random oracle~\cite{zhandry}. The amplitudes left on occupied slots are orthogonal to the uniform vector, so they sum to zero. In Carolan's permutation database~\cite{carolan}, an edge answers a query at either endpoint. We need a zero sum at both ends.

\begin{definition}[Zero marginals]\label{def:marginal}
A vector $\sum_{|D|=s}\ket D\,a_D$ with $s\ge1$ has \emph{zero marginals} if for every database $D_0$ of size $s-1$ and every endpoint $e$ missing from it,
\begin{equation}\label{eq:zero-marginal}
 \sum_{y\in\mathcal Y(D_0,e)}a_{D_0+(e,y)}=0.
\end{equation}
The amplitudes may themselves be vectors in external registers. For a permutation we sum over columns at each free row and over rows at each free column. Write $\mathcal B_s$ for this subspace and put $\mathcal B_0=\operatorname{span}\{\ket{\varnothing}\}$.
\end{definition}

A list of records is \emph{retained} if it is stored in external basis registers and, for each list value with record set $A$, the corresponding oracle component is supported on $\Omega(A)$. An evaluation trace just before reversal is an example. The list may depend on the oracle. Let $Q_{\rm list}$ apply $Q_A$ controlled by the list value. Recall that $N$ is the smallest function alphabet size or permutation size.

\begin{lemma}[Representation of queries and retained records]\label{lem:representation}
For $1\le u\le N/16$ there is an isometry
\[
 B:\cH_{\le u}\longrightarrow\bigoplus_{s=0}^{u}\mathcal B_s
\]
mapping $\cH_s$ onto $\mathcal B_s$ for each $s\le u$ and $\ket\omega$ to $\ket{\varnothing}$. The maps agree for different $u$ on their common domain. Extend $B$ by zero above its stated degree range when taking adjoints and products. With arbitrary auxiliary registers, the following estimates hold.

\emph{Query simulation.} The error in interchanging the representation and one query satisfies
\begin{equation}\label{eq:intertwine}
 \norm{BP-CTC B}_{\le u-1}\le 8\sqrt{u/N}.
\end{equation}
\emph{Retention.} If $\psi$ has degree at most $u$ and retains at most $\ell$ records, the component missing at least one of them satisfies
\begin{equation}\label{eq:trace-in-db}
 \norm{(I-Q_{\rm list})B\psi}\le 6\sqrt{\ell u/N}\norm\psi.
\end{equation}
For functions alone $B$ is defined on all degrees, query simulation is exact and the right-hand side of~\eqref{eq:trace-in-db} can be replaced by $\sqrt{2\ell/N}\norm\psi$.
\end{lemma}

The degree limits differ by one because~\eqref{eq:intertwine} must allow for the additional query $P$. Kim~\cite{kim} gives a stronger one-query estimate for a permutation. The estimates above suffice here.

\paragraph{A single function cell.}
For a cell with $R$ possible values adjoin an orthogonal empty symbol $\ket\bot$. In~\eqref{eq:swap} the base is locally $\ket\bot$ and the uniform extension is $w_D=R^{-1/2}\sum_y\ket y$. Restricting $C$ to the original answer space gives an isometry onto the orthogonal complement of $w_D$ in the enlarged space. It sends the uniform vector to $\ket\bot$ and fixes every mean-zero vector of answers. In particular,
\[
 C\ket y-\ket y=\frac{\ket\bot-w_D}{\sqrt R}.
\]
The norm $\sqrt{2/R}$ bounds the component missing a known answer $y$.

Tensor these maps over cells. In a product basis consisting locally of the uniform vector and its orthogonal complement, the span of indicators on at most $s$ cells is exactly the span of products with at most $s$ mean-zero factors. Indeed each indicator depends only on its specified cells, and each product expands in indicators on the cells with mean-zero factors. The isometry thus sends degree $s$ to exactly $s$ occupied cells with zero marginals. Conjugating the answer read at the queried cell by $C$ gives $CTC$ exactly.

\subsection{Partial Matchings and the Permutation Isometry}\label{sec:perm-rep}

A permutation imposes a constraint across rows. Occupying one row rules out its column at every other row. The database for a single permutation is therefore a partial matching between the rows and columns. We identify both sets with a set $V$ of size $R$ and write $\mathcal F_s$ for the matchings with $s$ edges.

\paragraph{The completion matrix.}
A matching $f$ extends to exactly $(R-s)!$ permutations. The normalized completion matrix of Carolan and Majenz~\cite{cm} maps $\ket f$ to the uniform unit vector on those permutations. In coordinates, $A_s:\mathbb C^{\mathcal F_s}\to\cH$ is given by
\begin{equation}\label{eq:matching-matrix}
 A_s(\pi,f)=\frac{\ind[f\subseteq\pi]}{\sqrt{(R-s)!}},
 \qquad f\in\mathcal F_s,\quad \pi\in\operatorname{Sym}(V).
\end{equation}
Its range is $\cH_{\le s}$. Indeed, an indicator for fewer than $s$ edges is a sum of size-$s$ indicators obtained by specifying partners for enough additional rows.

The adjoint goes in the direction we need, from complete tables to databases. Put $U_s=A_s^*|_{\cH_s}$. It is injective because $\ker A_s^*=(\im A_s)^\perp$. Summing its coefficients over the partners at a fixed free endpoint removes one edge constraint. The resulting sum vanishes by orthogonality to $\cH_{\le s-1}$. This works at either endpoint, so $U_s$ maps $\cH_s$ into $\mathcal B_s$.

To turn $U_s$ into an isometry we need to control the overlap of the columns of $A_s$. For $s=1$, a vector $v\in\mathcal B_1$ is an $R\times R$ matrix with zero row sums and zero column sums. Two different edges have no common completion if they conflict. Otherwise the corresponding columns have inner product $1/(R-1)$. Hence
\[
 (A_1^*A_1v)_{xy}
   =v_{xy}+\frac1{R-1}\sum_{x'\ne x,\ y'\ne y}v_{x'y'}
   =\frac{R}{R-1}\,v_{xy}.
\]
The zero sums reduce the entire sum over compatible edges to $v_{xy}$. At higher degrees the same cancellation leaves a sum over pairings of omitted rows and columns.

\begin{lemma}[Gram matrix on the zero-marginal space]\label{lem:gram}
For $s\ge0$ with $3s<R$ and $v\in\mathcal B_s$, one has $A_s v\in\cH_s$ and
\begin{equation}\label{eq:gram}
 \norm{(A_s^*A_s-I)v}\le
 \sum_{j=1}^s\frac{(s)_j}{(R-s)_j}\norm v
 \le\frac{s}{R-2s}\norm v,
\end{equation}
where $(a)_j=a(a-1)\cdots(a-j+1)$ and $(a)_0=1$. In particular $U_s$ maps $\cH_s$ bijectively onto $\mathcal B_s$.
\end{lemma}
\begin{proof}
Fix a matching $f$ of size $s$. The Gram entry at $(f,g)$ vanishes if $f$ and $g$ are incompatible. If they are compatible and share $s-j$ edges, their union leaves $R-s-j$ rows free. Counting common completions gives
\[
 (A_s^*A_s)(f,g)=\frac{(R-s-j)!}{(R-s)!}=\frac1{(R-s)_j}.
\]

\emph{Cancellation by zero marginals.}
Fix the common edges $h\subseteq f$ and temporarily order the $j$ remaining edges of $g$. Extend $v$ by zero on tuples with repeated endpoints. Write $X_f,Y_f$ for the rows and columns of $f$, and similarly for $h$. Each new edge $(x,y)$ initially has $x\notin X_f$ and $y\notin Y_f$. Fix its column $y$ and the other edges $g_0$. The zero marginal at $y$ gives
\begin{equation}\label{eq:row-restrict}
 \sum_{x\notin X_f}v_{g_0\cup\{(x,y)\}}
 =-\sum_{x\in X_f\setminus X_h}v_{g_0\cup\{(x,y)\}}.
\end{equation}
Rows of $h$ contribute zero because they are already occupied. Apply this identity to all $j$ rows and its transpose to all $j$ columns. The $2j$ minus signs cancel. The new edges must now pair the $j$ rows of $X_f\setminus X_h$ bijectively with the $j$ columns of $Y_f\setminus Y_h$. Each pairing occurs in $j!$ orders. Dividing by $j!$ removes the temporary ordering.

\emph{The remaining pairings.}
Write $\mathcal P(f,h)$ for these pairings, including the original pairing in $f$. We obtain
\begin{equation}\label{eq:repaired-pairings}
 (A_s^*A_s v)(f)=
 \sum_{j=0}^s\frac{1}{(R-s)_j}
 \underbrace{\sum_{\substack{h\subseteq f\\ |h|=s-j}}
              \ \sum_{\sigma\in\mathcal P(f,h)} v_{h\cup\sigma}}_{(M_jv)(f)}.
\end{equation}
The empty pairing gives $M_0=I$. For fixed $j$, $M_j$ is nonnegative with row sum $\binom{s}{j}j!=(s)_j$. It is symmetric because we can interchange the original and replacement pairings while keeping $h$ fixed. Its operator norm is therefore at most $(s)_j$. Subtracting $M_0$ and summing the remaining bounds gives the first inequality in~\eqref{eq:gram}. For the second use
\[
 \sum_{j=1}^s\frac{(s)_j}{(R-s)_j}
 \le \sum_{j=1}^{\infty}\left(\frac{s}{R-s}\right)^j
 =\frac{s}{R-2s}.
\]

\emph{Orthogonality to lower degrees.}
Take the inner product of $A_s v$ with the indicator of a matching $f$ of size $r<s$. Group the compatible matchings $g$ by their common edges $h$ with $f$. For $|h|=k$ the number of completions is constant within each group. Applying~\eqref{eq:row-restrict} to the $s-k$ new rows would require $s-k$ distinct rows among the $r-k$ available rows of $f$ outside $h$. This is impossible, so every group sum vanishes. Thus $A_s v\in\cH_s$.

Since $s/(R-2s)<1$, the Gram estimate makes $A_s$ injective on $\mathcal B_s$. We already have an injection $U_s$ in the opposite direction. The two finite-dimensional spaces therefore have equal dimension, proving the last assertion.
\end{proof}

\paragraph{Normalization.}
Take $1\le u\le R/16$ and set $U=\bigoplus_{s=0}^u U_s$. On $\mathcal B_s$, Lemma~\ref{lem:gram} identifies $U_s^*$ with $A_s$. We will also use a table of size $R-1$ after deleting one row and one column. Since $3u<R-1$, the lemma applies to both sizes. All squared singular values of the two maps lie in $[1-\epsilon,1+\epsilon]$ for
\begin{equation}\label{eq:gram-error}
 \epsilon=\frac{u}{R-1-2u}\le\frac{16u}{13R}\le\frac1{13}.
\end{equation}
Here $R-1-2u\ge13R/16$ since $R\ge16u$ and $u\ge1$. Replacing each singular value by one gives the isometry in the polar decomposition,
\begin{equation}\label{eq:normalize}
 B=U(U^*U)^{-1/2},\qquad
 \norm{B-U}\le\epsilon,\qquad \norm U\le2.
\end{equation}
The error bound follows from $|\sqrt x-1|\le |x-1|$ for $x\ge0$. The normalization acts separately at each degree, so increasing $u$ preserves all earlier maps. At degree zero $B$ sends the uniform table to the empty database.

\subsection{Comparison at a Fixed Row}

The isometry $B$ treats all rows alike. To analyze a query at $x$, we compare $CB$ with a second isometry that explicitly stores the edge at $x$. This is the row comparison of Kim~\cite{kim}. The second isometry makes the query exact, and its distance from $CB$ controls both errors in Lemma~\ref{lem:representation}.

Split the space of permutations into orthogonal subspaces, one for each value of $\pi(x)=y$. We call each subspace a \emph{slice}. Within the slice, deleting $(x,y)$ leaves a bijection on the remaining $R-1$ rows and columns. Let $K_j$ be the direct sum of the degree-at-most-$j$ spaces of these smaller tables. A matching indicator restricts to zero or to an indicator of at most the same degree on each slice. In the other direction, an indicator on a single slice needs at most one additional edge, namely $(x,y)$, on the full table. Thus
\begin{equation}\label{eq:two-diagonals}
 \cH_{\le j}\subseteq K_j\subseteq\cH_{\le j+1}.
\end{equation}
For $\psi\in K_u$ let $\psi_y$ be its component on the slice $\pi(x)=y$, with the edge removed. Apply the isometry $B^{x,y}$ of~\eqref{eq:normalize} to the reduced table on that slice. Let $\iota_{x,y}$ insert $(x,y)$ in each basis matching of the reduced database. Define
\begin{equation}\label{eq:expose-slice}
 W_x\psi=\sum_{y\in V}\iota_{x,y}B^{x,y}\psi_y.
\end{equation}
The summands have different stored answers at $x$, so their ranges are orthogonal and $W_x$ is an isometry. In particular, $TW_x=W_xP$ for a query at $x$. Write $W'_x$ for the map obtained by using $U^{x,y}$ in place of $B^{x,y}$.

\begin{lemma}[Comparison of the two isometries]\label{lem:slice}
For $1\le u\le R/16$, let $C$ be the exchange~\eqref{eq:swap} at row $x$ and take $\epsilon$ from~\eqref{eq:gram-error}. For $\varphi,\psi\in\cH_{\le u}$,
\begin{equation}\label{eq:slice}
 \big|\langle W_x\varphi,CB\psi\rangle-\langle\varphi,\psi\rangle\big|
 \le 5\epsilon\norm\varphi\norm\psi.
\end{equation}
In particular $\norm{CB-W_x}_{\le u}\le 4\sqrt{u/R}$. Both assertions hold for a fixed column with rows and columns interchanged.
\end{lemma}
\begin{proof}
By~\eqref{eq:normalize}, $\norm{W'_x-W_x}\le\epsilon$ on the orthogonal sum of slices. We first compare $\langle W'_x\varphi,CU\psi\rangle$ with $\langle\varphi,\psi\rangle$. Restoring the normalized maps changes the first inner product by at most
\[
 \big(\norm{B-U}+\norm{W_x-W'_x}\norm U\big)\norm\varphi\norm\psi
 \le 3\epsilon\norm\varphi\norm\psi.
\]

\emph{The two relevant degrees.}
Write $\varphi_j$ for the component of $\varphi$ in $K_j\ominus K_{j-1}$ and $\psi_s$ for the component of $\psi$ in $\cH_s$, with $K_{-1}=\{0\}$. By~\eqref{eq:two-diagonals}, if $j\le s-2$ then $K_j\subseteq\cH_{\le s-1}$, whereas if $j\ge s+1$ then $\psi_s\in K_{j-1}$. In either case $\langle\varphi_j,\psi_s\rangle=0$. Only $j=s-1$ and $j=s$ can contribute.

The database inner product has the same two diagonals. The component of $U_s\psi_s$ containing $x$ has zero row marginal, so $C$ fixes it at size $s$. The component missing $x$ goes to size $s+1$ under $C$. Since $W'_x\varphi_j$ has size $j+1$, it can overlap only the first component for $j=s-1$ and only the second for $j=s$.

\emph{The diagonal $j=s-1$.}
For $s\ge1$ the part of $U_s\psi_s$ containing $x$ is $W'_x\operatorname{proj}_{K_{s-1}}\psi_s$. Indeed, at a matching $\{(x,y)\}\cup f$ the coefficient of $U_s\psi_s$ is
\[
 \frac{1}{\sqrt{(R-s)!}}
 \sum_{\substack{\pi(x)=y\\f\subseteq\pi}}\psi_s(\pi).
\]
Within the slice the $s-1$ constraints of $f$ have exactly this normalization, since $(R-1)-(s-1)=R-s$. Their indicator lies in $K_{s-1}$. For $s\ge2$ the inclusion $K_{s-2}\subseteq\cH_{\le s-1}$ shows that $\psi_s$ has no component in $K_{s-2}$. Thus projecting onto $K_{s-1}$ keeps exactly the degree $s-1$ contribution on the slices. By the Gram estimate on the smaller tables the error on this diagonal is
\[
 \left|\big\langle\varphi_{s-1},
 ((W'_x)^*W'_x-I)\operatorname{proj}_{K_{s-1}}\psi_s\big\rangle\right|
 \le\epsilon\norm{\varphi_{s-1}}\norm{\psi_s}.
\]

\emph{The diagonal $j=s$.}
For a size-$s$ base $D$ missing $x$,
\[
 \langle w_D,W'_x\varphi_s\rangle
 =\frac{1}{\sqrt{R-s}\sqrt{(R-1-s)!}}
    \sum_{\pi\supseteq D}\varphi_s(\pi)
 =(A_s^*\varphi_s)(D).
\]
Each permutation occurs in exactly the slice indexed by its answer at $x$. On a matching containing $x$, $A_s^*\varphi_s$ vanishes because the slice test uses only $s-1$ further constraints. Since $C$ sends each base missing $x$ to $w_D$, summing these coefficients against those of $U_s\psi_s$ gives
\[
 \langle W'_x\varphi_s,CU_s\psi_s\rangle
   =\langle A_s^*\varphi_s,A_s^*\psi_s\rangle
   =\langle\varphi_s,A_s A_s^*\psi_s\rangle.
\]
On $\cH_s$ the operator $A_s A_s^*$ agrees with $U_s^*U_s$. Hence the difference from $\langle\varphi_s,\psi_s\rangle$ is at most $\epsilon\norm{\varphi_s}\norm{\psi_s}$.

By Cauchy--Schwarz, the error summed over each diagonal is at most $\epsilon\norm\varphi\norm\psi$. The two diagonals and the normalization error give the factor $2+3=5$ in~\eqref{eq:slice}. Taking $\varphi=\psi$ and using that both maps preserve norms gives
\[
 \norm{(CB-W_x)\psi}^2
 =2\norm\psi^2-2\operatorname{Re}\langle W_x\psi,CB\psi\rangle
 \le 10\epsilon\norm\psi^2\le \frac{16u}{R}\norm\psi^2.
\]
Transposing every matching preserves~\eqref{eq:matching-matrix} with $\pi$ replaced by its inverse and interchanges the two marginal conditions. Thus the same $B$ works for columns.
\end{proof}

\subsection{The Two Estimates for a Shared Oracle}

\begin{proof}[Proof of Lemma~\ref{lem:representation}]
For a single permutation, $B$ is the isometry in~\eqref{eq:normalize}. We first check the two estimates for this isometry.

\emph{One query.}
For a forward query at $x$, the relation $TW_x=W_xP$ gives
\[
 C(BP-CTC B)=(CB-W_x)P-T(CB-W_x).
\]
If the input has degree at most $u-1$, then $P$ produces degree at most $u$. Each term on the right therefore costs at most $4\sqrt{u/R}$ by Lemma~\ref{lem:slice}. This proves~\eqref{eq:intertwine} for the chosen row. The column assertion gives the same estimate for an inverse query.

\emph{One retained record.}
Here the input may already have degree $u$. Fix an edge $e'=(x,y)$ and abbreviate $Q_{\{e'\}}$ by $Q_{e'}$. For a vector $\psi$ supported on $\pi(x)=y$, the matching in $W_x\psi$ always contains $e'$. In a block at $x$ with base size at most $u$, at most one extension contains this edge. Its coefficient in $w_D$ is at most $1/\sqrt{R-u}$. Since $C-I=-\ket v\bra v$ and $\norm v=\sqrt2$, this gives $\norm{(C-I)Q_{e'}}\le\sqrt{2/(R-u)}$ on those blocks. Using $B=C(CB)$ and $(I-Q_{e'})W_x\psi=0$, we get
\[
 \norm{(I-Q_{e'})B\psi}
 \le\norm{(CB-W_x)\psi}+\norm{(C-I)W_x\psi}
 \le 6\sqrt{u/R}\norm\psi.
\]

\emph{Independent tables.}
Take the tensor product of the function and permutation isometries, using one permutation factor per key. For factor $i$ write $\cH_{i,r}$ and $\mathcal B_{i,r}$ for its two degree-$r$ spaces. At total degree $s$,
\[
 \cH_s=\bigoplus_{\sum_i r_i=s}\bigotimes_i\cH_{i,r_i},
 \qquad
 \mathcal B_s=\bigoplus_{\sum_i r_i=s}\bigotimes_i\mathcal B_{i,r_i}.
\]
The first identity follows by factoring the indicators in~\eqref{eq:degree} over tables and taking successive orthogonal differences. For the second, each zero-marginal condition fixes all records on the other tables and acts on its own factor. Their intersection imposes the single-table condition on each factor. The product isometry therefore maps the first sum onto the second. For a single query or a single retained record, fix the endpoint and the degrees on all other tables. Taking the orthogonal direct sum of the resulting estimates replaces $R$ by the lower bound $N$ without a factor for the number of endpoints, tables or keys.

\emph{A retained list.}
Fix a value of the external list registers, with record set $A$. The oracle component satisfies every record in $A$. The indicator that some record is missing is at most the number of missing records. As an inequality of diagonal operators this is
\[
 I-Q_A\preceq\sum_{e'\in A}(I-Q_{e'}).
\]
Taking the expectation on the represented vector bounds its squared missing-record norm by the sum of at most $\ell$ single-record bounds. For a component of squared norm $p$, each term is at most $36pu/N$. For a function record the single-cell calculation gives $2p/N$. Summing over orthogonal list values and taking the square root gives~\eqref{eq:trace-in-db} and its function-only version.
\end{proof}

%% file: sections/06-lifting.tex
\section{From Local Changes to Collapsing}\label{sec:proof}

The decoder identifies a message while its evaluation trace is present. The verifier must then erase that trace, and the player can make more queries. We need to show that copying the decoded value privately has little effect on these later operations. The key quantity is the largest fraction of available answers that change the decoder when a record is inserted.

\subsection{Copying a Function of the Database}

For a finite-valued function $\lambda$ of the database, let $M_\lambda$ add a fixed binary encoding of $\lambda(D)$ to a separate target by XOR. We write $[A,B]=AB-BA$. The commutator $[M_\lambda,CTC]$ measures the error in exchanging the order of the copy and one database query.

For random functions, the change probability $\chi_s(\lambda)$ of Definition~\ref{def:change} is a form of the instability of the partition into level sets of $\lambda$~\cite{cdhz}. The indicator case appears in~\cite{cms}, and the stability of a single-cell lookup underlies online extraction~\cite{online}. For permutations we compute the fraction over the partners still available at the queried row or column.

\begin{lemma}[Sparse changes]\label{lem:sparse}
Suppose $\chi_s(\lambda)\le\eta$. On the query blocks~\eqref{eq:query-block} with base size at most $s$,
\[
 \norm{[M_\lambda,CTC]}\le 8\sqrt{2\eta}.
\]
Let $\cE$ be an event that persists under insertion, excludes the empty database and satisfies $\chi_s(\ind_{\cE})\le\eta$. If $\xi_t$ is the state after $t\le s$ database queries from the empty database, with arbitrary external isometries between queries, then
\[
 \norm{P_{\cE}\xi_t}\le 2t\sqrt{2\eta},
\]
where $P_{\cE}$ projects onto databases in $\cE$.
\end{lemma}
\begin{proof}
Fix the endpoint and the base $D$. Let $E$ project onto extensions whose $\lambda$ value differs from $\lambda(D)$. The uniform extension $w_D$ assigns the same squared amplitude to each available answer. Thus for $v=\ket D-w_D$ from~\eqref{eq:swap},
\[
 \norm{Ev}^2=\norm{Ew_D}^2\le\eta.
\]

\emph{Exchanging the copy and the query.}
Subtract from $M_\lambda$ the operation that adds $\lambda(D)$ throughout this block. The difference $A$ has norm at most two and satisfies $A=EA=AE$. Since $C-I=-\ket v\bra v$ and $\norm v=\sqrt2$,
\[
 \norm{A(C-I)},\ \norm{(C-I)A}\le 2\sqrt{2\eta}.
\]
The subtracted operation commutes with $C$, so $\norm{[M_\lambda,C]}=\norm{[A,C-I]}\le4\sqrt{2\eta}$. The copy and the read $T$ act on separate targets. Consequently
\[
 [M_\lambda,CTC]=[M_\lambda,C]TC+CT[M_\lambda,C].
\]
The two terms give the first bound. The blocks are orthogonal even when the endpoint is in superposition.

\emph{Entering the event.}
If $D\in\cE$, the entire block lies in $\cE$. Otherwise the same calculation with $\lambda=\ind_{\cE}$ gives $\norm{P_{\cE}v}\le\sqrt\eta$. In either case
\[
 \norm{P_{\cE}C(I-P_{\cE})}\le\sqrt{2\eta}.
\]
Split a unit input into its components inside and outside $\cE$. The first can contribute at most its original norm after reflection, and the second adds at most $\sqrt{2\eta}$. A query has two reflections. The read $T$ and all external operations preserve the norm in the event. The initial norm is zero, and the database grows by at most one record per query. Summing the increments over $t$ queries proves the second bound.
\end{proof}

\subsection{Comparison Along an Adaptive Computation}

A challenge can occur after different numbers of queries on different histories. We keep an inaccessible copy of the classical decisions as in Section~\ref{sec:model}. On a history with $p$ queries the oracle has degree at most $p$, since projecting onto a classical decision acts only on external registers. Fix a challenge number and pause each history just after its digest has been copied. If the challenge never occurs, keep that history at termination as an orthogonal inactive branch. All later operations on that branch are the identity.

Write $S=q+2jL$ for the total query budget, including challenge evaluations and reversals. The normalized state at this point has the form
\begin{equation}\label{eq:adaptive-degree}
 \psi=\sum_{p=0}^{S}\ket p\psi_p,\qquad
 \psi_p\in\cH_{\le p}\otimes\mathcal H_{\rm ext},\qquad
 \sum_p\norm{\psi_p}^2=1.
\end{equation}
Here $p$ counts all primitive calls so far. The register $\ket p$ records only the classical schedule. The other external registers, including the activity flag, belong to $\mathcal H_{\rm ext}$. Each summand has at most $S-p$ calls left, so its degree stays at most $S$ even through reversal. No estimate is conditioned on reaching the chosen challenge.

\begin{lemma}[Comparison during a computation]\label{lem:compare}
Consider a computation with at most $s$ primitive calls and $s+1\le N/16$. Use the isometry $B$ of Lemma~\ref{lem:representation} with $u=s+1$. At any point let $\psi$ be the state of the complete-oracle computation. Write $\widehat\psi=B\psi$ for its representation and $\xi$ for the state obtained by running the computation from the empty database with queries $CTC$. The external operations are the same in both computations. Then
\[
 \norm{\widehat\psi-\xi}\le\epsilon_s,\qquad
 \epsilon_s=8s\sqrt{(s+1)/N}.
\]
The same bound holds for the rest of the computation started from $B\psi$ at an intermediate point, provided $s$ includes the queries already made.
\end{lemma}
\begin{proof}
For each query, unitarity of $CTC$ and~\eqref{eq:intertwine} give
\[
 \norm{BP\psi-CTC\,\xi}
 \le \norm{(BP-CTC B)\psi}+\norm{B\psi-\xi}
 \le 8\sqrt{(s+1)/N}+\norm{B\psi-\xi}.
\]
External isometries commute with $B$. The initial discrepancy is zero because $B\ket\omega=\ket{\varnothing}$, or because we start the remaining computation at $B\psi$. Summing over at most $s$ queries proves the estimate. For an adaptive schedule, perform the next query on each continuing history and act as the identity on completed histories. The degree bound applies on every history by~\eqref{eq:adaptive-degree}. Errors on orthogonal histories add in squared norm, so the same estimate applies to their superposition.
\end{proof}

\subsection{Collision and Measurement Bounds}

\begin{proof}[Proof of Theorem~\ref{thm:quant}]
We use the two bounds of Lemma~\ref{lem:sparse} with the change probabilities of Lemma~\ref{lem:change}. The event bound controls the norm on $\bad$. The commutator bound lets us postpone a copy of $\dec_z$.

\paragraph{Collision resistance.}
Append the two forward evaluations to the player's computation and keep both traces. This costs at most $Q=q+2L$ queries in total. Use $B$ with $u=Q+1$. In the database computation the norm on $\bad$ is at most $2Q\sqrt{2\eta_d(Q)}$. Lemma~\ref{lem:compare} adds at most $\epsilon_Q$ when passing to the represented final state of the complete-oracle experiment.

On a successful report, either the database is bad or at least one of the two traces is incomplete in the database, by Corollary~\ref{cor:trace}. The traces together retain at most $2L$ records. The representation preserves the success probability because $B$ acts only on the oracle register. By~\eqref{eq:trace-in-db}, for every player with success probability $p$,
\[
 \sqrt p\le
 2Q\sqrt{2\eta_d(Q)}+\epsilon_Q+6\sqrt{2L(Q+1)/N}.
\]
Squaring and using $2L\le Q$ proves~\eqref{eq:collbound}.

\paragraph{One measurement challenge.}
Compare two experiments that differ only in whether the verifier measures the message in a chosen challenge. Pause as in~\eqref{eq:adaptive-degree}, after copying the digest and before reversing the evaluation. The verifier still holds a trace of at most $L$ records. Use $u=S+1$ and write $\widehat\psi=B\psi$ for the representation of the complete-oracle state. Let $\xi$ denote the state at the same point in the simulation from the empty database. Lemmas~\ref{lem:sparse} and~\ref{lem:change} bound its norm on $\bad$. Transferring this estimate to $\widehat\psi$ by Lemma~\ref{lem:compare} gives
\[
 \norm{P_{\bad}\widehat\psi}
 \le \norm{P_{\bad}\xi}+\norm{\widehat\psi-\xi}
 \le 2S\sqrt{2\eta_d(S)}+\epsilon_S.
\]

There are two ways to fill a fresh private register. Let $J$ copy the submitted message into it, implementing the extra measurement. Let $M$ copy $\dec_z(D)$ into the same register, controlled by the permanent private copy of the digest $z$. Use a common encoding that includes $\bot$. On inactive histories the retained list is empty and both operators are the identity.

Let $U$ denote the remainder of the computation with database queries, including reversal of the chosen evaluation. Our comparison is
\[
 UJ\widehat\psi\ \longrightarrow\ UM\widehat\psi\ \longrightarrow\ MU\widehat\psi .
\]
The first step replaces the message by the decoder's answer in the private register. The second moves that copy past all remaining queries. We bound the two errors separately.

\emph{Agreement at the trace.}
On every good database containing the trace, Corollary~\ref{cor:trace} gives $\dec_z(D)=m$. Thus $J$ and $M$ agree on the entire corresponding subspace. On the rest their difference has norm at most two. The preceding estimate controls the bad databases. Applying~\eqref{eq:trace-in-db} to the retained list in $\psi$ bounds the component of $\widehat\psi$ missing a trace record. Together these give
\begin{equation}\label{eq:copy}
 \norm{(J-M)\widehat\psi}
 \le 2\left(2S\sqrt{2\eta_d(S)}+\epsilon_S+
             6\sqrt{L(S+1)/N}\right).
\end{equation}

\emph{Postponing the copy.}
The computation $U$ may use the player's copy of the digest. It leaves the private digest and the copy target untouched, so all its nonquery operations commute with $M$. For one query Lemma~\ref{lem:sparse} applies separately to each private digest value $z$. The estimate of Lemma~\ref{lem:change} is uniform in $z$. Moving $M$ across at most $S$ queries therefore costs
\[
 \norm{(UM-MU)\widehat\psi}\le 8S\sqrt{2\eta_d(S)}.
\]
For the summand of~\eqref{eq:adaptive-degree} with $p$ calls already made, $B$ gives database size at most $p$ and there are at most $S-p$ calls left. The copy preserves database size, so every query uses a block within the size limit. Although $M\widehat\psi$ may lie outside the image of $B$, the database queries are unitary on this entire space.

\emph{Acceptance probabilities.}
At the end, $M$ acts only on private registers. The player therefore has identical acceptance probabilities on $MU\widehat\psi$ and $U\widehat\psi$. Moreover,
\[
 \norm{UJ\widehat\psi-MU\widehat\psi}
 \le \norm{(J-M)\widehat\psi}+\norm{(UM-MU)\widehat\psi}.
\]
By Lemma~\ref{lem:compare}, the represented final states of the two complete-oracle experiments are within $\epsilon_S$ of $UJ\widehat\psi$ and $U\widehat\psi$, respectively. This application uses $J\widehat\psi=BJ\psi$ and $\widehat\psi=B\psi$ as the two starting states. Only the intermediate comparison uses $M\widehat\psi$.

For an acceptance operator $0\le E\le I$ and unit vectors $v,w$,
\begin{align*}
 |\langle v,Ev\rangle-\langle w,Ew\rangle|
 &\le |\langle v-w,Ev\rangle|+|\langle w,E(v-w)\rangle|\\
 &\le 2\norm{v-w}.
\end{align*}
Thus the advantage for changing this one challenge is at most
\[
 4\epsilon_S+2\norm{(J-M)\widehat\psi}+2\norm{(UM-MU)\widehat\psi}.
\]
By~\eqref{eq:copy} and $2L\le S$, this is $O\bigl(S(\sqrt{\eta_d(S)}+\sqrt{(S+1)/N})\bigr)$. Changing the $j$ challenges one at a time and summing these differences proves~\eqref{eq:measbound}.
\end{proof}

\subsection{Equivalence and the Fixed-Pair Criterion}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
First suppose $m\mapsto\alpha(m)$ is eventually injective and $h=\omega(\log n)$. A uniform $h$-bit label requires at least $2^h$ possible answers at each row, so $N\ge2^h$. Hence the size restriction of Theorem~\ref{thm:quant} holds eventually for any polynomial query and challenge budgets.

For polynomial $s$ we have $J(s)\le K(2s+2)$ because $a\le2^a$. Thus
\[
 A(s)\le 2K(2s+2)^2+(s+1)K(2s+2).
\]
Applying~\eqref{eq:sparsity} at $2s+2$ shows that $A(s)2^{-\rho}$ is negligible. Since $(s+d)2^{-h}$ is also negligible, so is $\eta_d(s)$. The bound~\eqref{eq:measbound} gives collapsing. Lemma~\ref{lem:two} then gives quantum collision resistance and, in turn, classical collision resistance.

Conversely, suppose the hash is classically collision resistant. By Lemma~\ref{lem:necessity}, distinct messages with the same root tuple would give a certain collision without queries. Thus the root tuple must be injective for all sufficiently large $n$. This proves the list assertion under its length hypothesis.

For one root we must also deduce the length condition. If $h\le C\log n$ for a fixed $C$ infinitely often, choose two legal messages independently of the oracle at each such parameter. Their terms are eventually distinct, so Lemma~\ref{lem:necessity} gives success at least $n^{-C}-\negl(n)$ along this subsequence. This contradicts classical collision resistance.
\end{proof}

Both uses of classical collision resistance in this proof involve a pair chosen without asking for a single primitive value. This yields the following criterion.

\begin{corollary}[Pairs chosen before any queries]\label{cor:fixed-pair}
Under the single-root hypotheses of Theorem~\ref{thm:main}, the hash is collapsing if and only if
\[
 \max_{\substack{m,m'\in\cM_n\\m\ne m'}}
 \Pr_{\cO}[H^\cO(m)=H^\cO(m')]=\negl(n).
\]
\end{corollary}
\begin{proof}
The maximum equals $p_C^{\CR}(0)$. At each $n$ the player may choose a maximizing pair independently of $\cO$, and randomizing the choice cannot improve on the maximum. Lemma~\ref{lem:two} gives necessity. Conversely, the preceding argument deduces eventual injectivity and $h=\omega(\log n)$ from the negligibility of $p_C^{\CR}(0)$ alone. Theorem~\ref{thm:main} then gives collapsing.
\end{proof}

The maximum requires a uniform bound over pairs. No efficient procedure for finding a maximizing pair is assumed.

%% file: sections/07-applications.tex
\section{Hash Constructions}\label{sec:applications}

The examples differ in the part of an address that still carries information about a preceding state when the message varies. We compute this part for each layout and check separately that the root terms determine the message. Each security conclusion uses the stated ideal primitive. In particular, a rank calculation on the wiring of a concrete hash does not establish that its compression function or permutation behaves like a random table.

\subsection{Four Iterations with the Same Bound}\label{sec:chains}

Encode each message injectively as a nonempty sequence $m_1,\ldots,m_\ell$ of at most $L$ blocks. The encoding and initial state are public and fixed. Each mode reuses its primitive for all blocks, and every permutation is available to the player in both directions.

\paragraph{Merkle--Damg{\aa}rd and Davies--Meyer.}
Both modes maintain a $c$-bit chaining value. Merkle--Damg{\aa}rd (MD) uses a random compression function $F$. Davies--Meyer uses an ideal cipher with independent permutations $P_m$ on $c$ bits, keyed by the block. Their respective updates for $1\le i\le\ell$ are
\[
 s_i=F(s_{i-1},m_i),\qquad
 s_i=P_{m_i}(s_{i-1})+s_{i-1}.
\]

\paragraph{Sponge and Sponge-F.}
Both modes use a uniform permutation $P$ on $r+c$ bits. Write the state as an $r$-bit outer word $t_i$ and a $c$-bit capacity word $w_i$. Ordinary sponge absorption uses
\[
 (t_i,w_i)=P(t_{i-1}+m_i,w_{i-1}).
\]
Its first rate output consists of the outer coordinates of the final state~\cite{fips}. For Sponge-F~\cite{spongef}, start at $(0,\mathrm{IV})$ and fix a nonzero $\theta\in\F_2^c$. The update is
\begin{align*}
 u_i&=t_{i-1}+m_i,&v_i&=w_{i-1}+\ind[i=\ell]\theta,\\
 (t_i,d_i)&=P(u_i,v_i),&w_i&=d_i+v_i .
\end{align*}
In particular, the last feed-forward adds $v_\ell=w_{\ell-1}+\theta$. The first output block comes from the resulting capacity $w_\ell$.

For the first three modes take any fixed rank-$h$ linear projection of the final state as the digest. For Sponge-F take $h$ fixed distinct coordinates of the final capacity, possibly all $c$ bits.

\begin{corollary}[Iterated hashes]\label{cor:chain}
Suppose $c=\omega(\log n)$ and there are at least two legal messages for all sufficiently large $n$. In each of the four modes, classical collision resistance, quantum collision resistance and collapsing are equivalent to $h=\omega(\log n)$. For $Q=q+2L$, $S=q+2jL$, $j\ge1$ and $S+1\le 2^c/16$,
\begin{align*}
 p_Q^{\CR}(q)&=O\bigl(Q^3(2^{-c}+2^{-h})\bigr),\\
 \Delta_j(q)&=O\bigl(jS^{3/2}(2^{-c/2}+2^{-h/2})\bigr).
\end{align*}
\end{corollary}
\begin{proof}
Use a separate type for the first call, with the initial state in its offset. For Sponge-F the type also specifies whether to add $\theta$, even when the first call is also the last. Every subsequent call has one port.

\emph{Uniformity at a fixed row.}
Let $\mathcal W$ be the message block space in the first two modes. Write $s$ or $(t,w)$ for the preceding state, and $y$ or $(t',d)$ for the full answer. In the table, $v$ is the actual capacity input, including any final offset.
\[
\begin{array}{llll}
\toprule
 \text{Mode}&\text{Address}&\text{Free space }U&\text{New state}\\
\midrule
 \text{MD}&(s,m)&0\times\mathcal W&y\\
 \text{Davies--Meyer}&(m,s)&\mathcal W\times0&y+s\\
 \text{Sponge}&(t+m,w)&\F_2^r\times0&(t',d)\\
 \text{Sponge-F}&(t+m,v)&\F_2^r\times0&(t',d+v)\\
\bottomrule
\end{array}
\]
For a fixed address the new state is a translation of the uniform answer. The prescribed label is a surjective linear image of this state, hence uniform as well.

\emph{The local conditions.}
In each mode every nonzero coefficient difference is the map of the single incoming state. This remains true when we compare initial, ordinary and final calls. Modulo $U$, that map retains the full chaining value in the first two modes and the capacity in the two sponge modes. The rank is $c$ in all four cases. For Davies--Meyer, fixing the key leaves no data bits free. For the sponge modes, $r$ of the $r+c$ bits are free. The inverse codimension is therefore $c$ whenever the primitive is a permutation. There are only a constant number of types, so Lemma~\ref{lem:fan} gives sparsity.

\emph{Recovery of the blocks.}
Every call after the first retains its predecessor as a variable with nonzero coefficient. Counting the calls along the root term down to the constant first term recovers $\ell$. We now know the positions of the initial and final offsets. At each step the constant part determines the block and the variable identifies the preceding term. Thus the root term determines the block sequence and hence the message.

Theorem~\ref{thm:main} gives the equivalence. For the bounds, $a=1$, $\rho=c$ and $d=1$ give
\[
 A(s)=O(s+1),\qquad
 \eta_1(s)=O\bigl((s+1)(2^{-c}+2^{-h})\bigr).
\]
Substitute these estimates and $N\ge2^c$ into Theorem~\ref{thm:quant}.
\end{proof}

\subsection{Additional Output Blocks}

If the first output block already defines a collapsing hash, a fixed digest may include further blocks computed with the same permutation. This is the paired-output composition property of Fehr~\cite{fehr} and Gunsing and Mennink~\cite{trees}, applied to the challenge in Section~\ref{sec:model}.

\begin{corollary}[Extending a measured digest]\label{cor:extend}
If $G$ is collapsing and $A$ has a clean deterministic evaluation of polynomial query cost, then $m\mapsto(G(m),A(m))$ is collapsing under the same oracle interface.
\end{corollary}
\begin{proof}
Request a challenge for $G$. On the resulting message register, compute $A$, measure its output and erase its workspace by reversing the evaluation. In both experiments this adds the measured output register and multiplies each matrix unit in~\eqref{eq:channel} by $\ind[A(m)=A(m')]$. The resulting channels are exactly those for the pair. The extra forward and reverse queries over all challenges have polynomial total cost.
\end{proof}

For example, one can keep a full first rate block of superlogarithmic length and append further squeeze blocks. This conclusion concerns the measurement of the specified digest. Quantum indifferentiability of a variable-length output would also require a simulator.

\subsection{Counters, Flags and Fixed Input Fields}

\paragraph{HAIFA.}
In the HAIFA iteration of Biham and Dunkelman~\cite{haifa}, model $F(s,m,t,\sigma)$ as a public random function. Here $t$ counts processed bits and $\sigma$ is a public salt. Fix the salt and output length. Even if we include the entire message, counter and salt fields in the free subspace, the preceding state occupies its own $w$-bit field. Projection onto this field gives rank $w$. The call deriving the initial value from public parameters has a constant term. Each further term retains its predecessor and records the block and counter. With an injective encoding and $h$ fixed output coordinates, the root term determines the message. For $w=\omega(\log n)$, Theorem~\ref{thm:main} therefore gives collapsing when $h=\omega(\log n)$.

\paragraph{The BLAKE2 compression layout.}
Consider the following parameterized version of the layout analyzed by Luykx, Mennink and Neves~\cite{blake2}. Model the internal keyed permutation as a full ideal cipher on $2w$ bits, with the block $m$ as key and $4\mid w$. For $w$-bit words $s,\mathrm{IV},y_L,y_R$ and $w/4$-bit counter and flag fields $t,f$, put
\begin{align*}
 x&=(s\Vert 0^{w/2}\Vert t\Vert f)+(0^w\Vert\mathrm{IV}),\\
 y_L\Vert y_R&=P_m(x),\qquad s'=y_L+y_R+s .
\end{align*}
The row fixes $s$ as the left half of $x$, so the XOR of the two uniform answer halves with $s$ gives a uniform state. The free key, counter and flag fields leave the $w$ state bits intact. At a fixed key, at most $w/2$ of the $2w$ data bits are free, giving inverse codimension at least $3w/2$.

Start with a fixed public state and encode each message injectively into a nonempty sequence of triples $(m,t,f)$. The term depth gives the number of triples, and each term records one key and both auxiliary fields. Thus the root identifies the message. For $w,h=\omega(\log n)$, Theorem~\ref{thm:main} gives collapsing for any $h$ fixed distinct coordinates of the final state. This conclusion uses the full ideal cipher. The weakly ideal cipher considered in~\cite{blake2} requires a separate argument.

\subsection{Single-Word Ideal-Cipher Modes}\label{sec:pgv}

The PGV family illustrates the separate role of the inverse condition. Using the indexing of Black, Rogaway, Shrimpton and Stam~\cite{pgv}, a step on a $b$-bit state $s$ and block $m$ has the form
\[
 s'=P_k(x)+z,\qquad k,x,z\in\{C,s,m,s+m\},
\]
where $C$ is a fixed word. Consider the 24 choices for which the row $(k,x)$ determines both $s$ and $m$. There are six ordered pairs of distinct elements of $\{s,m,s+m\}$ and four choices of $z$ for each pair.

\begin{corollary}[Invertible two-word layouts]\label{cor:pgv}
For $b=\omega(\log n)$ the local conditions hold for the 16 choices with $k=m$ or $k=s+m$. With a fixed initial word, injective encoding into nonempty block sequences and the full last state as digest, their iterations are collapsing. The eight choices with $k=s$ have inverse codimension zero.
\end{corollary}
\begin{proof}
Write $v_s,v_m\in\F_2^2$ for the coefficient columns of the state and message in $(k,x)$ at each bit position. They are independent, so the state has rank $b$ after taking the quotient by the message direction. Since the row determines $z$, translating the answer by $z$ preserves uniformity. These two facts hold for all 24 choices.

If $k=m$ or $k=s+m$, fixing the key and the preceding state fixes the message and hence the data input. The inverse codimension is $b$. If $k=s$, the data input is $m$ or $s+m$ and can take every value. Its codimension is zero.

For the 16 choices whose keys include $m$, the number of types is constant. Each term retains its predecessor, and its offset identifies the block as in Corollary~\ref{cor:chain}. Thus Theorem~\ref{thm:main} applies.
\end{proof}

In the first column of Figure~2 of~\cite{pgv} the 16 layouts are $H_5$ through $H_{20}$. Matyas--Meyer--Oseas and Miyaguchi--Preneel both use $k=s$. Their inverse codimension is zero, so this criterion gives no security conclusion for either mode.

\subsection{Two Roots from One Cipher}\label{sec:two-roots}

The Hirose update used in MDPH~\cite{mdph} computes two output words by calling the same cipher twice under one key. Given a pair of $b$-bit state words $(a_0,b_0)$ and a block $m$, compute
\[
 R_\delta=P_{m\Vert b_0}(a_0+\delta)+a_0+\delta,\qquad
 \delta\in\{0,\Delta\},
\]
where $\Delta$ is a fixed nonzero word. The next state is $(R_0,R_\Delta)$ in this order. Start with two fixed words. As in MDPH, a specified constant may be added to the first state word immediately before the last update. Output both final words.

\begin{corollary}[Hirose iteration]\label{cor:hirose}
With an injective encoding into nonempty block sequences of polynomial length, a public two-sided ideal cipher and $b=\omega(\log n)$, the ordered two-word output is collapsing.
\end{corollary}
\begin{proof}
The message occupies only the first part of the key. The preceding words occupy the data input and the remaining key slot. Every nonzero coefficient difference therefore retains at least one full word, even when a single child supplies both ports. The forward rank and inverse codimension are $b$. Both calls interpret a row with data input $x$ and answer $y$ in the same way, using $y+x$ as state and label. This value is uniform at a fixed row. The initial and final offsets require only a constant number of types.

In each step the two data constants differ by $\Delta$, so the two terms are distinct. The positions of the variables in the next step identify the ordered pair of preceding terms. The depth gives the number of blocks, and the key prefix at every step gives the block itself. Hence the ordered pair of root terms determines the message. Apply Theorem~\ref{thm:main} with $d=2$.
\end{proof}

\subsection{Ordered Trees and Shared Rows}\label{sec:trees}

Consider an ordered tree evaluated with a public random function. Use its $c$-bit answer as both state and label. Each internal call has $a$ separate slots for child labels, with unused slots set to zero. Free message bits occupy separate coordinates. A fixed role bit distinguishes leaves from internal calls. More generally, give layouts with different slot allocations distinct role codes.

Assume that the ordered tree, its offsets and its occupied slots determine the input. For example, if the input distinguishes copying a subtree from sharing it, that distinction must be encoded explicitly. Both representations give the same canonical term if the offsets do not record the distinction.

\begin{corollary}[Ordered slots]\label{cor:tree}
Under these hypotheses, with polynomially many types and $c=\omega(a\log n)$, the root label is collapsing.
\end{corollary}
\begin{proof}
Different role codes give disjoint addresses even when every port is zero. Within a layout each occupied slot contains the identity map on its child. A nonzero coefficient difference has a full identity in at least one slot. Projection away from the message coordinates preserves this slot, giving~\eqref{eq:forward} with $\rho=c$. There is no inverse interface. Lemma~\ref{lem:fan} gives sparsity.

The canonical expression specifies the occupied slots and the child in each, including repeated uses of one child. Recursion recovers the ordered tree and all its offsets. These determine the input by assumption, so Theorem~\ref{thm:main} applies.
\end{proof}

\paragraph{Domain separation in BLAKE3.}
The unkeyed BLAKE3 layout~\cite{b3} uses the block field in two ways. Within a chunk it carries message bytes, and the preceding state occupies the chaining-value field. At a parent call the two halves of the block field carry the two child values. The \texttt{PARENT} flag separates the two sets of rows. The \texttt{ROOT} flag marks the root output calls, of which we use the first, with output counter zero.

Model a complete compression call as a uniform random function of the chaining value, block words, counter, block length and flags. Use the first $c$ answer bits as both state and label. Within either layout each nonzero coefficient difference retains $c$ bits. Parent terms identify the ordered chunks. Inside each chunk the block lengths and zero-padded data recover the original bytes, including the empty input. For a parameterized family with these fields, adequate length ranges and $c=\omega(\log n)$, Theorem~\ref{thm:main} gives collapsing for the first $c$ output bits.

\paragraph{Child digests absorbed as message blocks.}
ParallelHash~\cite{sp} and the long branch of KangarooTwelve~\cite{k12} absorb child digests as part of the root input string. At the level of individual permutation calls the same rate coordinates can then carry arbitrary message bits in one call and a child digest in another. Suppose the first type admits a full free rate block, so $U=\F_2^r\times\{0\}$. A nonzero map sending part of a child digest into the rate has image in $U$. Whenever the two types use the same permutation and their address sets intersect, selecting just this child port gives projected rank zero by Example~\ref{ex:blocks}. In particular, the sets intersect if the first type allows a freely varying preceding state.

A domain separator on a whole input string need not separate the rows of every permutation call. This explains the difference from the \texttt{PARENT} bit above. More generally, the test ranges over all connections allowed by the types, including some that a particular evaluation graph may exclude. A failed comparison therefore limits this proof method. The security of the construction may still follow from a separate composition argument.